\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage[left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multicol,graphicx}
\usepackage{longtable}
\usepackage{enumitem}
\usepackage[dvipsnames]{xcolor}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[colorlinks=true,linkcolor=linkred,citecolor=citeblue,urlcolor=urlgreen,pdfusetitle,bookmarksnumbered=true,pdflang={en}]{hyperref}

\makeatletter
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}%
  {1.5ex plus .3ex}{.6ex}{\normalfont\bfseries}}
\makeatother
\setlist[enumerate]{itemsep=2pt, topsep=3pt}
\setlist[itemize]{itemsep=2pt, topsep=3pt}
\allowdisplaybreaks[1]
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\cO}{\mathcal O}
\author{Vedran Men\dj{}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\date{30 December 2026}
\newcommand{\reviewtitle}{\maketitle\tableofcontents}
\tikzset{mid/.style={draw,rounded corners=1pt,align=center,font=\small,inner sep=5pt},
main/.style={mid,thick,fill=black!5},ext/.style={mid,dashed,draw=citeblue},
arr/.style={-{Stealth[length=2mm]}}}
\title[Integral boundaries of Picard--Fuchs periods]{From Picard--Fuchs equations to integral\\ boundaries of truncated periods}
\subjclass[2020]{11S80, 12H25, 14F30, 33C20}
\keywords{Picard--Fuchs equation, Gauss--Manin connection, Mahler expansion, Frobenius, moment, supercongruence}
\newcommand{\A}{\mathcal A}
\newcommand{\norm}[2]{\lVert #1\rVert_{#2}}

\begin{document}
\begin{abstract}
We give a criterion for expressing a linear observation on truncated
solutions of a polynomial differential equation as a finite collection
of boundary terms, with one common interpolating function. It applies
at ordinary and singular centres and admits finite lattice tests for each finite prefix of moments. For a smooth proper Gauss--Manin system on a good
residue disc we prove automatic solvability for observations killing
the horizontal solutions, with an explicit logarithmic bound on
primitive coefficients. We give the exact extra test for an integral
restricted interpolant in divided powers and reduce regular singular germs with algebraic
exponents to a finite jet. At a regular singularity, a meromorphic
Frobenius comparison with finite poles in both directions suffices
on the original disc. We give the converse in terms of an analytic
Laurent gauge when the Frobenius power may vary. For square systems a residue determinant and the dimension of the analytic kernel characterize preservation of the full lattice of divided-power observations. For an individual observation of a logarithmic system
with a meromorphic frame, pole clearing reduces the problem to a
forced tail and a finite lattice condition. The construction keeps all shifts of the
equation and specializes to the boundary observed at a complex
multiplication point.
\end{abstract}
\reviewtitle
\par\medskip\begingroup\small\noindent\textbf{Main results.} \hyperref[t:any]{\ref*{t:any}~obstruction}
$\cdot$ \hyperref[t:geom]{\ref*{t:geom}~geometry}
$\cdot$ \hyperref[t:cut]{\ref*{t:cut}~cutoffs}
$\cdot$ \hyperref[t:germ15]{\ref*{t:germ15}~singular germs}
$\cdot$ \hyperref[t:mer16]{\ref*{t:mer16}~fixed radius}
$\cdot$ \hyperref[t:univ17]{\ref*{t:univ17}~integral observations}
$\cdot$ \hyperref[t:row18]{\ref*{t:row18}~logarithmic systems}.\par\endgroup\medskip

\section{The question and main results}
V.~Men\dj{}u\v{s}i\'c posed the following question for two
products of trinomials. If $W_r$ is the weighted sum of length
$mp^r$ and $d_r=W_r-p\sigma W_{r-1}$, what governs the change
of $d_r$ with $r$? To see the issue, suppose integral data satisfy
\[
 v_r=p^2Jv_{r-1}+O(p^{3r}),\qquad
 d_r=p^2c v_{r-1}+O(p^{3r}).
\]
Here $v_r$ is a column and $c$ a row. Substitution gives
$d_r-p^2d_{r-1}\in p^{3r-1}\Z_p$ when $r\ge2$ and $cJ=c$.
Indeed the leading term is $p^4(cJ-c)v_{r-2}$ and the earlier
errors gain two powers of $p$. The two trinomials and the
general row criterion appear in \cite[\S12]{CompV}. In a scalar example this can look like an
eigenvalue question. A homogeneous transport specifies which
linear combination to subtract. The surviving quantity comes
from applying an inhomogeneous operator at the cutoff. These are
two separate steps even when the eigenvalue is known exactly.

The arithmetic inputs in our applications include the frame and
interpolation methods of Z.-H.~Sun \cite{SunI,SunL,SunQ}, the
initial evaluations and local splitting of Y.-T.~Li and Z.-H.~Sun
\cite{LS}, and earlier joint work \cite{Joint}. In particular
\cite[(8.2)]{SunL} already treats variable positive lengths, and
\cite[Corollary 9.2]{LS} gives the initial congruence at 1458.
For an account of the four modular families see \cite{II}.
Our purpose here is to isolate the analytic input for a general
differential equation and give the precise additional requirement
for integrality.

Let $K$ be a finite extension of $\Q_p$, with $v(p)=1$, $v(0)=+\infty$,
$|x|=p^{-v(x)}$, integer ring $\cO$ and uniformizer $\pi$.
Write $\A$ for functions analytic on $|z|<1$ over $K$.
For $c>0$ set
\[
 \norm{\sum f_jz^j}{c}=\sup_j |f_j|p^{-cj},
 \qquad u=1+z,\qquad \theta=u\,d/dz .
\]
Membership means $|f_j|p^{-cj}\to0$ for every $c>0$.
Use maximum norms on vectors and matrices. All observations and functionals are continuous and $K$-linear. A continuous functional
$Z:\A\to K$ is bounded by a constant times one such norm.
Fix $a\in\cO^\times$, $x=au$ and
\[
 L=\sum_{i=0}^d x^i P_i(\theta),\qquad P_i\in K[T].
\]
This includes every scalar rational equation after clearing
denominators and powers of $x$. The presentation chosen matters
at a singularity. Here and below $Z$ is the given discrepancy,
before a primitive is chosen.

\begin{introtheorem}[Exact obstruction at any centre]\label{t:any}
Fix $c>0$ and $B\in\mathbb R$. The following are equivalent.
\begin{enumerate}
\item For each polynomial $y\in K[z]$ one has
$|Z(y)|\le p^B\norm{Ly}{c}$.
\item There exists a continuous $\Lambda:\A\to K$ such that
$Z=\Lambda L$ and $|\Lambda(f)|\le p^B\norm f c$.
\item There is a series $Q(X)=\sum_{j\ge0}q_j\binom Xj$ with
$v(q_j)\ge cj-B$ satisfying, for $n\ge0$,
\[
 Z(u^n)=\sum_{i=0}^d a^iP_i(n)Q(n+i).
\]
\end{enumerate}
No surjectivity or regularity hypothesis on $L$ is required.
The same equivalence holds for an arbitrary sequence of bounds
$v(q_j)\ge w_j$ with $w_j\ge cj-B$, replacing $p^B\norm f c$
by $\sup_j |f_j|p^{-w_j}$ and making the same replacement for $Ly$.
\end{introtheorem}
See Section~\ref{s:proof}. The weighted form distinguishes integral
values on $\Z_p$ from integral coefficients of a restricted series.

Let $r=\max_i\deg P_i\ge1$. In ordinary derivative coordinates
write $L=\sum_{i=0}^r b_i(z)(d/dz)^i$. Suppose $b_r^{-1}$ is
analytic and bounded on the disc. Put
$Y=(y,y',\ldots,y^{(r-1)})^{\mathsf t}$. Then $Ly=f$ means
\[
 Y'=A(z)Y+b(z)f,\qquad b=b_r^{-1}e_r .
\]
Here $A$ has ones on the superdiagonal and last row
$(-b_i/b_r)_{0\le i<r}$, and $e_r$ is the last coordinate column.
For a matrix series $W$ let $|W|_0$ denote the supremum of its
coefficient norms. A bounded frame change means that both directions
have finite coefficient norm.

\begin{introtheorem}[Geometric automaticity]\label{t:geom}
Suppose the homogeneous system is a differential subquotient of
a system with a horizontal Frobenius isomorphism over the disc,
in bounded frames. More precisely, take $q$ a positive power of $p$,
and a matrix $F$ with $|F|_0,|F^{-1}|_0<\infty$ carrying solutions
at $z^q$ to solutions at $z$. Use bounded, compatibly split vector
bundle frames for the subquotient, as in Section~\ref{s:frob}.
There is a unique linear right inverse $\mathcal I$ normalized by
zero initial jets. For some explicit constants $C,\kappa\ge0$
depending only on these data, for every $n\ge1$,
\[
 v([z^n]\mathcal I f)\ \ge\
 \min_{0\le i<n}v(f_i)-C-2\kappa\lceil\log_q(n+1)\rceil
                          -\lfloor\log_p n\rfloor .
\]
A continuous $Z$ factors as in Theorem~\ref{t:any} for some $c,B$
if and only if it vanishes on all $r$ independent homogeneous
solutions. The interpolant $Q$ is then unique. This applies to
the ordinary cyclic charts of smooth proper Gauss--Manin systems
with good integral model as specified in Corollary~\ref{c:gm}.
\end{introtheorem}
The proof is in Section~\ref{s:frob}. The logarithmic loss is
essential, even for the constant family. Theorem~\ref{t:log} adds
a unipotent singular chart. Theorem~\ref{t:dp} gives an exact
integral test directly on the input observation in divided powers,
without computing a Frobenius matrix.

\begin{introcorollary}[All cutoff lengths]\label{t:cut}
Under any of the equivalent conditions in Theorem~\ref{t:any},
let $\sum_{n\ge0}g_n x^n$ be a formal solution at zero. For $N\ge1$
put $S_N=\sum_{n<N}g_nx^n$ and set $g_k=0$ for $k<0$. Then
\[
 \boxed{\displaystyle
 Z(S_N)=\sum_{\ell=0}^{d-1} a^{N+\ell}Q(N+\ell)
 \sum_{i=\ell+1}^d P_i(N+\ell-i)g_{N+\ell-i}.}
\]
The series at zero need not converge at $a$.
\end{introcorollary}
The proof in Section~\ref{s:cut} shows how the width $d$ of the
operator controls the number of upper terms. It is distinct from
the differential order $r$.

\begin{introtheorem}[Regular singular germs]\label{t:germ15}
For a regular singular operator in Euler form at $z=0$ with
rational indicial roots and unit leading factor, let $M$ be the
last nonnegative integer root or $-1$ if none exists. On a
sufficiently small disc the kernel and cokernel of $L$ are
identified by truncation with those of its matrix through $M$.
A continuous observation factors through $L$ if and only if
it kills the lifted jet kernel.
\end{introtheorem}
See Theorem~\ref{t:res15} for the estimates, a full-disc version
after a change of frame on a finite cover, and
Corollary~\ref{c:res15} for the remaining integral test.
Theorem~\ref{t:small15} characterizes the allowable indicial
polynomials for the small-disc assertion uniformly over equations.
It includes arbitrary algebraic-number exponents.

\begin{introtheorem}[Fixed radius]\label{t:mer16}
For the regular singular system $\delta Y=A(z)Y$ of Theorem~\ref{t:germ15}
with arbitrary initial exponents, take $q=p^a>1$ and
$\varphi=z^q u(z)$ with $u(0)=1$, $|u-1|_0<1$. Suppose
$F,F^{-1}$ have bounded Laurent coefficients and finite poles, with
\[
 \delta F=A F-(\delta\varphi/\varphi)F A(\varphi).
\]
Then all exponents are rational with denominators prime to $p$.
The jet description holds on $|z|<1$ with polynomial coefficient
loss for the normalized right inverse.
\end{introtheorem}
Theorem~\ref{t:pole16} proves this by reducing the residue
and iterating the comparison on Laurent coefficients.
Corollary~\ref{c:analytic16} gives a converse for analytic gauges
and separates the coefficient growth required for continuity
from the stronger polynomial bound.

\begin{introtheorem}[Universal integral test]\label{t:univ17}
Let $L=\sum_i B_i(z)(d/dz)^i$ be a finite square system of size $b$
over $\cO[[z]]$, with analytic kernel of finite dimension $d$ on
the open unit disc. Let $\mathcal D$ be observations
$Z(y)=\sum_{n\ge0}\lambda_n^{\mathsf t}D^ny(0)$, $D=d/dz$,
with integral $\lambda_n\to0$. Form the determinant $\Delta_L$
of $\sum_i X^i\bar B_i(d/dX)^{\mathsf t}$ on $\kappa[X]^b$ over
$\kappa[W]$, $\kappa=\cO/\pi$, $W=X^p$. Then
\[
 \boxed{\ \{Z\in\mathcal D: Z|_{\ker L}=0\}
          =\{\Lambda L:\Lambda\in\mathcal D\}
 \ \Longleftrightarrow\ \Delta_L\ne0,\quad\deg_W\Delta_L=d.\ }
\]
In this case the integral factor is unique and has the norm
of $Z$ in the coefficient lattice.
\end{introtheorem}
Section~\ref{s:dual17} proves the test. Corollary~\ref{c:geom17}
specializes it to integral ordinary and Euler presentations.

\subsection{One observation at a singularity}
For $L=(z\,d/dz)I-A(z)$, suppose $A$ is analytic on the disc
and an invertible Laurent frame $G$ reduces the system to a
constant $R$ with rational spectrum in $[0,1)$. Let $G,G^{-1}$
be analytic away from zero with finite poles there. Choose
$d\ge1$ and $e\ge0$ clearing the poles of $G$ and $G^{-1}$,
respectively. In Theorem~\ref{t:row18}, each factor through $L$
has uniquely determined divided-power coordinates from $d+e$
onwards. A finite system on the first $d+e$ coordinates then
decides the remaining obstruction. The tail itself has a finite
integrality test for exponentially decaying observations with
effective data, as detailed in Corollary~\ref{c:row18}.

\section{Proof strategy and dependencies}
\begin{center}
\begin{tikzpicture}
\node[ext,text width=53mm] (l) at (-3.3,0) {Smooth proper direct image\\Ogus and Lazda \cite{Lazda}};
\node[ext,text width=53mm] (r) at (3.3,0) {Compactness of $\cO$\\binomial inversion};
\node[mid,text width=53mm] (a) at (-3.3,-1.55) {Frobenius recursion\\Lemma~\ref{l:growth}};
\node[main,text width=53mm] (b) at (3.3,-1.55) {Weighted extension\\Theorem~\ref{t:any}};
\node[main,text width=53mm] (c) at (-3.3,-3.1) {Primitive estimates\\Theorem~\ref{t:geom}};
\node[main,text width=53mm] (d) at (3.3,-3.1) {Formal solution and cutoff\\Corollary~\ref{t:cut}};
\node[mid,text width=116mm] (e) at (0,-4.7) {Moment tests and CM specialization\\
Sections~\ref{s:int} and \ref{s:cm}};
\foreach \i/\j in {l/a,r/b,a/c,b/d,c/e,d/e}
 \draw[arr] (\i)--(\j);
\draw[arr] (b.south west)--(c.north east);
\end{tikzpicture}
\end{center}
Dashed boxes record background inputs. A thick border marks a
main result. The bottom step also needs an arithmetic observation
to obtain a specific multiplier. The abstract criterion is proved
independently of the geometric branch.
\begin{center}
\begin{tikzpicture}
\node[mid,text width=39mm] (a) at (-4.8,0) {Integral moments\\Proposition~\ref{p:lattice}};
\node[ext,text width=38mm] (b) at (0,0) {Central variable\\cf.~\cite{KE17}};
\node[mid,text width=39mm] (c) at (4.8,0) {Analytic kernel\\B, D or E};
\node[main,text width=64mm] (u) at (0,-1.5) {Universal integrality\\Theorem~\ref{t:univ17}};
\node[mid,text width=74mm] (v) at (0,-2.9) {Leading coefficient and Euler tests\\Corollary~\ref{c:geom17}};
\foreach \s/\t in {a/u,b/u,c/u,u/v}\draw[arr] (\s)--(\t);
\end{tikzpicture}
\end{center}
The kernel dimension can also be supplied independently.
For the individual test in Section~\ref{s:gauge18}, Theorem~\ref{t:mer16}
provides one source of a Laurent frame. The proof works with any
such frame satisfying the indicated spectrum condition.
\section{Extension with prescribed denominators}\label{s:proof}
The equivalence is a weighted form of linear functional extension.
We include the proof to retain exact norm constants, particularly
when radii are outside the value group.

\begin{proof}[Proof of Theorem~\ref{t:any}]
Set $N(f)=\sup_j|f_j|p^{-w_j}$. This norm is dominated by
$p^B\norm f c$. Suppose the inequality holds on polynomials.
If $Ly=Ly'$ then the inequality for $y-y'$ gives $Z(y)=Z(y')$.
Consequently $\lambda(Ly)=Z(y)$ defines a functional of norm
at most one on $L(K[z])$ with the $N$ norm.

We extend to each monomial in turn. Given a subspace $V$ with
such a functional and a vector $t$ outside it, assigning the value
$b$ at $t$ is allowed precisely when
\[
 |b-\lambda(v)|\le N(t-v)\qquad(v\in V).
\]
Indeed scale any vector $at+v'$ with $a\ne0$ by $1/a$ and take
$v=-v'/a$. For $v,w\in V$, the distance of the two centres is at
most $N(v-w)\le\max(N(t-v),N(t-w))$. The corresponding closed
balls therefore intersect and one contains the other. The ball for
$v=0$ is compact since $K$ is locally compact. The finite intersection
property inside it gives an allowed value. Induct on $1,z,z^2,\ldots$
and use the union of the extensions. We now have a functional on
polynomials, still of norm at most one.

Put $q_j=\lambda(z^j)$. Then $v(q_j)\ge w_j$, and on $\A$ set
$\Lambda(f)=\sum_j f_jq_j$. The terms tend to zero by the bound
on $w_j$. The nonarchimedean triangle inequality gives
$|\Lambda(f)|\le N(f)$. Polynomials are dense on the open disc
in the family of Gauss norms by Taylor truncation. Differentiation
is continuous in each norm since it costs at most $p^c$ in
$\norm{\cdot}c$. Multiplication by a polynomial is continuous
as well. Thus $Z=\Lambda L$ on all of $\A$.

Conversely the norm bound for a factorization implies the stated
inequality. Finally $\Lambda(u^n)=\sum_{j=0}^n\binom njq_j=Q(n)$
and $L(u^n)=\sum_i a^iP_i(n)u^{n+i}$. This gives the third
condition. Given the third condition the same series constructs
$\Lambda$ and the two functionals agree on the basis $u^n$ of
the polynomials, hence on $\A$. This proves Theorem~\ref{t:any}.
\end{proof}

\begin{proposition}[Finite systems and exact feasibility]\label{p:smith}
For $m\ge0$ let $M_{nj}=[z^j]L(u^n)$ for $0\le n\le m$ and
$0\le j\le m+d$. Set $h_j=\lceil w_j/v(\pi)\rceil$.
The weighted criterion holds if and only if for every $m$,
\[
 (Z(u^n))_{0\le n\le m}\in
    M\operatorname{diag}(\pi^{h_j})\cO^{m+d+1}.
\]
Each of these conditions is a finite lattice calculation.
For each fixed $m$, one may equivalently clear denominators
and test the resulting system modulo $\pi^b$ for every $b\ge1$.
\end{proposition}
\begin{proof}
There are no missing columns because $L(u^n)$ has degree at most
$n+d$. The bounds on $q_j$ say exactly that
$q_j=\pi^{h_j}z_j'$ with $z_j'\in\cO$. Necessity follows by
substitution. For sufficiency take the solutions of the first
$m+1$ equations in the compact product $\prod_{j\ge0}\cO$,
leaving later coordinates free. They are nested nonempty closed
sets. A point in their intersection solves all equations.
The finite image lattice is compact and therefore closed, so
solvability modulo every power implies membership after clearing
denominators. Equivalently use elementary divisors over $\cO$.
A zero diagonal entry requires exact vanishing of the corresponding
transformed coordinate. At fixed precision this tests only a
congruence, not that exact equality.
\end{proof}

\section{The boundary of an arbitrary formal solution}\label{s:cut}
\begin{proof}[Proof of Corollary~\ref{t:cut}]
The coefficient of $x^k$ in the full equation is
$\sum_{i=0}^d P_i(k-i)g_{k-i}=0$. For $k<N$ all these
terms occur in $LS_N$. For $k\ge N+d$ none do. For
$k=N+\ell$, $0\le\ell<d$, the term occurs precisely when
$0\le N+\ell-i<N$. The upper inequality reads $i>\ell$ and
negative subscripts contribute zero. This gives the inner sum
of Corollary~\ref{t:cut}. Apply $\Lambda$ to $LS_N$ and use
$\Lambda(x^k)=a^kQ(k)$. This proves the corollary, even when
some intermediate $g_j$ vanish.
\end{proof}
For a lower endpoint $M$ subtract the formula at $M$. For
$d=1$, $L=P(\theta)-CxH(\theta)$, one has
$P(N)g_N=CH(N-1)g_{N-1}$. The upper coefficient is
$-CH(N-1)g_{N-1}=-P(N)g_N$, recovering the sign of
\cite[Theorem 12.7]{II}. A vanishing boundary for a particular
solution need not determine the interpolant when some of its
coefficients are zero. The criterion is for the observation on
all polynomials.

\section{Good reduction and the cost of integration}\label{s:frob}
The mechanism is Frobenius descent for Taylor solutions, often
called Dwork's trick \cite{Ked}. We bound both fundamental matrices
since an inhomogeneous equation uses both. No assumption about an
ordinary Newton polygon is involved.

\begin{lemma}[Coefficient growth]\label{l:growth}
Let $U'=A_0U$, $U(0)=I$ in formal power series over $K$ with
$A_0$ analytic. Suppose a horizontal isomorphism
$F:(z\mapsto z^q)^*A_0\to A_0$ has bounded entries and bounded
inverse. Define $\kappa=\log_p(|F|_0|F^{-1}|_0)\ge0$ and
$h(n)=\lceil\log_q(n+1)\rceil$. Then
\[
 |[z^n]U|,\ |[z^n]U^{-1}|\le p^{\kappa h(n)} .
\]
If $H$ is the normalized solution of a differential subquotient
in bounded adapted frames, the right side becomes
$p^{\alpha+\kappa h(n)}$ for a constant $\alpha\ge0$.
\end{lemma}
\begin{proof}
Formal existence and uniqueness follow recursively by dividing
the coefficient of degree $n$ of $A_0U$ by $n+1$ for the next
coefficient. Horizontality says
$F'=A_0F-qz^{q-1}F A_0(z^q)$. Differentiate and compare initial
values to obtain
\[
 U(z)=F(z)U(z^q)F(0)^{-1},\qquad
 U(z)^{-1}=F(0)U(z^q)^{-1}F(z)^{-1}.
\]
After $h$ iterations the central series has no nonconstant term
of degree below $q^h$. Taking $h=h(n)$ leaves only
the identity there through degree $n$. Each pair of outer
factors costs at most $|F|_0|F^{-1}|_0$, giving the assertion.

For a filtration by differential subbundles use a frame whose
first blocks span the filtered steps. If the frame matrix in
the old basis is $C(z)$, the normalized solution is now
$C(z)^{-1}U(z)C(0)$. Its inverse has the reversed factors.
The system is block triangular, so uniqueness gives triangular
solutions and the diagonal blocks solve the induced equations.
The diagonal blocks of the inverse are the corresponding inverses.
The convolution bound permits
$\alpha=\log_p(|C|_0|C^{-1}|_0)$, adding the corresponding
constants for successive changes. No horizontal splitting of the
filtration and no separate Frobenius on a chosen block were used.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:geom}]
Let $H$ be the normalized solution in the companion frame.
The lemma proves convergence on the open disc for $H,H^{-1}$.
For any analytic $f$ define
\[
 \mathcal I f=e_1^{\mathsf t}H(z)
             \int_0^z H(t)^{-1}b(t)f(t)\,dt .
\]
An integral denotes the formal antiderivative with zero constant
term. Its convergence follows since division by $j$ costs at most
$p^{\lfloor\log_p j\rfloor}$. Differentiation of the entire vector
gives $Y'=AY+bf$. Its first $r-1$ equations give the successive
ordinary derivatives of the first component. Its last equation
is $Ly=f$. All initial entries vanish and uniqueness follows
from the formal recurrence.

A term contributing to degree $n$ comes from degrees $i,j,k,l$
of $H,H^{-1},b,f$ with $i+j+k+l=n-1$, divided by $j+k+l+1$.
The lemma bounds each of the first two factors by
$p^{\alpha+\kappa h(n)}$. Taking
$C=2\alpha+\max(0,\log_p |b|_0)$ proves the coefficient bound.
In particular, for $t>c>0$ set
\[
 D(t,c)=C+\sup_{n\ge1}
 \{2\kappa h(n)+\lfloor\log_p n\rfloor-(t-c)n\}.
\]
Multiplying the bound by $p^{-tn}$ and using
$|f_l|\le p^{cl}\norm f c$ gives
$\norm{\mathcal I f}{t}\le p^{D(t,c)}\norm f c$.
The supremum is finite, with the tail controlled by a linear
function of $\log(n+1)$ minus $(t-c)n$. This proves continuity.

If $Z$ kills the homogeneous solutions, apply it to
$y-\mathcal I Ly$, which is homogeneous, to get
$Z=(Z\mathcal I)L$. The converse follows by evaluation on the
kernel. Any factor must equal $Z\mathcal I$ by surjectivity,
and all its moments are determined. The columns of $H$ give
$r$ solutions with independent initial jets. This proves
Theorem~\ref{t:geom}.
\end{proof}

\begin{corollary}[Smooth proper families]\label{c:gm}
Let a smooth proper family over a smooth curve have a smooth proper
lift over a smooth integral neighbourhood at $p$, initially over
an unramified integer ring with finite residue field. Take relative
de Rham cohomology in any degree, with its Gauss--Manin connection,
on a neighbourhood where the cohomology bundle and the required
frames are free after inverting $p$. On the residue disc of a
rational point of the special base, choose an integral \'etale
coordinate centred at a lift. Any ordinary scalar Picard--Fuchs
equation obtained from a differential subquotient there satisfies
Theorem~\ref{t:geom} if the adapted frames, the cyclic frame and
their inverses are bounded and $b_r^{-1}$ is bounded analytic.
This includes algebraic frame matrices regular with invertible
reductions there. One may extend coefficients after construction.
\end{corollary}
\begin{proof}
The smooth proper direct image of the constant coefficient has
a convergent Frobenius isocrystal by Ogus's construction, as
recalled in \cite[\S3, Propositions 3.1(2) and 3.2]{Lazda}. Its realization on
the smooth lift has the Gauss--Manin connection and horizontal
Frobenius. For constant coefficients the relative de Rham complex
on the smooth proper lift computes the realization, by the
crystalline to de Rham comparison. More explicitly, on the
completion at the chosen residue point the smooth coordinate
identifies the base with $\cO_K[[z]]$. We evaluate the crystal on
the successive infinitesimal neighbourhoods in this lift. The
Poincar\'e resolution on the smooth lift gives the relative
de Rham complex, and the two pullbacks on the first neighbourhood
of the diagonal give its Gauss--Manin connection. Equivalently
one may use the convergent realization on the whole affine formal
neighbourhood and restrict the resulting matrices.

Iterate Frobenius through the residue degree $f$ so that it acts
trivially on the unramified coefficient field. Use the lift
$z\mapsto z^{p^f}$, obtained locally by formal \'etaleness from
the coordinate line. It fixes the chosen centre and reduces to
the required power map. The Frobenius and its inverse are maps
of the realized finite locally free modules after inverting $p$.
In the local frame they have entries in $\cO_K[[z]][1/p]$,
since on the affine formal neighbourhood a single power of $p$
clears the finitely many entries of each matrix. Restriction to
the completed disc preserves this bound. These are exactly the
bounded matrices used in Lemma~\ref{l:growth}. This also explains
why an arbitrary analytic matrix on the open disc, with no
coefficient bound, would not suffice. Apply the lemma to the
indicated filtration and cyclic chart.
\end{proof}

For a fixed algebraic smooth proper family over a number field
and a fixed nonsingular algebraic chart at a point, this gives
the local assertion outside finitely many primes. Indeed spread
out the family, filtration and chart over the ring of integers
with finitely many elements inverted. Shrink the base about the
point so that the frames and their inverses and the inverse leading
coefficient are regular. Smoothness and properness persist after
excluding finitely many primes, as do the finitely many identities
of the frame changes and the differential equations. Remove the
ramified primes and primes of nonunit centre, and make the finite
unramified residue extension needed for a rational reduction.
This assertion fixes the family and chart in advance.

\subsection{A direct criterion on a disc without Frobenius}
At any ordinary centre, let $H$ be the unique formal fundamental
matrix in companion coordinates. The following are equivalent.
\begin{enumerate}
\item $H,H^{-1}$ converge on the open unit disc.
\item There is an analytic horizontal basis on the disc with
invertible initial jet matrix, whose determinant has no zeros
over the completed algebraic closure on that disc.
\end{enumerate}
Normalize the basis at zero to get $H$ by uniqueness. On each
smaller closed disc a nowhere vanishing determinant is a unit
in the Tate algebra, so the adjugate gives the inverse. Conversely
the columns of $H$ have the asserted properties. A horizontal
basis with independent initial jets automatically has nonzero
determinant throughout the disc. Its determinant solves
$w'=(\operatorname{tr} A)w$, and a zero forces all its Taylor
coefficients there to vanish by recurrence, contradicting the
identity principle. With this test the same integral formula
works, with the actual norms of $H,H^{-1}$ in place of the
explicit logarithmic estimate. For an arbitrary ordinary equation
over $K$ a smaller disc always works. To see this, rescale to a
disc on which the rescaled system has integral coefficients.
The recursion gives the bound $|1/n!|$ in degree $n$ for the
matrix and its inverse by induction, so any further radius
less than $p^{-1/(p-1)}$ suffices. At singular centres we retain
Theorem~\ref{t:any}, including its norm obstruction.

\section{A singular chart with a logarithmic connection}\label{s:log}
Let $\delta=z\,d/dz$ and
\[
 L=B(z)\left(\delta^r+\sum_{i=0}^{r-1}a_i(z)\delta^i\right),
 \qquad a_i(0)=0 ,
\]
with analytic coefficients and bounded $B,B^{-1}$. We keep the
polynomial presentation at the start of the paper when taking
cutoffs. Put $A$ for the companion matrix in $\delta$-jets,
$N=A(0)$, so $N^r=0$. A logarithmic frame means a matrix $H$
with $H(0)=I$ and $\delta H=AH-HN$.

\begin{theorem}[Unipotent centre]\label{t:log}
Suppose $H,H^{-1}$ are analytic on the open disc with coefficient
bounds $p^{\alpha+\kappa h(n)}$ as in Lemma~\ref{l:growth}.
This holds in particular if there is a bounded horizontal matrix
$F$ with bounded inverse for the logarithmic system and the lift
$z^q$, in the given frame. Then
\[
 \ker L=K e_1^{\mathsf t}H e_1,\qquad
 L\A=\{f\in\A:f(0)=0\}.
\]
A continuous observation factors as in Theorem~\ref{t:any} for
some $c,B'$ exactly when it kills the displayed solution.
The moments of the factor are unique except for $q_0$. A normalized
inverse on the image has the bound of Theorem~\ref{t:geom}
with $r\lfloor\log_p n\rfloor$ in place of $\lfloor\log_p n\rfloor$
and input minimum over $1\le i\le n$.
\end{theorem}
\begin{proof}
Formal existence and uniqueness of $H$ follow since on matrices
$nI-\operatorname{ad}N$ is invertible for $n\ge1$. Indeed the
commutator is a difference of commuting nilpotents, hence nilpotent.
For the Frobenius assertion horizontality gives
$\delta F=AF-q F A(z^q)$ and $NF(0)=qF(0)N$.
Differentiating $F(z)H(z^q)F(0)^{-1}$ therefore gives the same
frame equation with initial value $I$. The iteration proving
Lemma~\ref{l:growth} applies without change, including the inverse.

In the equation $\delta Y=AY+e_r f/B$, substitute $Y=HV$.
Its coordinate of degree zero requires $-NV_0=e_r f(0)/B(0)$.
The last row of $N$ is zero and $\ker N=K e_1$. Thus $f(0)=0$
is necessary, and we can then choose $V_0=0$. For $n>0$ use
\[
 V_n=\left(\sum_{j=0}^{r-1}N^j/n^{j+1}\right)
          [z^n](H^{-1}e_r f/B).
\]
Multiplication by $nI-N$ telescopes to the identity. The matrix
norm costs at most $p^{r\lfloor\log_p n\rfloor}$. Multiplication
by the two frame matrices and $B^{-1}$ gives the asserted bound
with $C=2\alpha+\max(0,\log_p |B^{-1}|_0)$. The first $r-1$
equations again identify the jets. The same calculation with
$f=0$ gives the kernel. Let $T$ be this inverse extended by
first subtracting $f(0)$. The bound proves continuity as before.
Since $y-TLy$ is homogeneous, take $\Lambda=ZT$ when $Z$
annihilates the kernel. Two choices differ by a multiple of
evaluation at zero, proving the moment statement.
\end{proof}

\begin{example}[All rational complementary parameters]
Take $x=1+z$, $t=1-x=-z$, $0<s<1$ rational, $s\in\Z_p$.
The Gauss equation is symmetric in $x$ and $1-x$ after removing
the scalar factors from the Euler presentation. Explicitly,
\[
 x(1-x)y''+(1-2x)y'-s(1-s)y=0
\]
is unchanged by the substitution. Multiplying by $t$ gives
$\delta^2-t(\delta+s)(\delta+1-s)$, with $B=1-t$.
We verify the required frame without a Frobenius hypothesis.
In the variable $t$ set
\[
 b_n=\frac{(s)_n(1-s)_n}{(n!)^2},\quad
 d_n=b_n\sum_{i=0}^{n-1}\left(
 \frac1{s+i}+\frac1{1-s+i}-\frac2{i+1}\right).
\]
For $b=\sum b_nt^n$, $d=\sum d_nt^n$, take
\[
 H=\begin{pmatrix} b&d\\ \delta b&b+\delta d\end{pmatrix}.
\]
Indeed replace $s,1-s,1,1$ in the two numerator and two denominator
rising factorials by their translates by $\epsilon$ and multiply
the series by $t^\epsilon$. Applying the operator leaves just
$\epsilon^2t^\epsilon$ by the ratio of successive coefficients.
In the formal logarithm ring take the constant and linear terms
in $\epsilon$. The solutions are $b$ and $b\log t+d$.
Their jet matrix is $H(I+N\log t)$, proving the frame equation.
This is the classical logarithmic solution construction, cf.\
\cite{Mirror}. Binomial integrality gives $b_n\in\Z_p$.
Writing $s=a/D$ in lowest terms, $p\nmid D$, every positive
numerator $a+Di$ or $D-a+Di$ is at most $Dn$ for $i<n$.
Hence $v(d_n)\ge-\lfloor\log_p(Dn)\rfloor$ for $n>0$.
Finally $\delta\det H=t\det H/(1-t)$ by the trace and
$\det H(0)=1$, giving $\det H=1/(1-t)$. The adjugate has the same
logarithmic growth. This proves all bounds with $q=p$ and
suitable $\alpha,\kappa$. The calculation is for the stated
multiple of the equation. Dividing by $t$ changes the image of
the operator at the centre.
\end{example}

\section{Exact tests for integral primitives}\label{s:int}
Here $Q$ is the observed primitive of Theorem~\ref{t:any}.
The coefficients of $\mathcal I f$ and the values of $Q$ answer
different integrality questions.

\begin{proposition}[Two lattices]\label{p:lattice}
For the indicated Mahler expansion, $Q(\Z_p)\subset\cO$ exactly
when $v(q_j)\ge0$ for all $j$. One has $Q\in\cO\langle X\rangle$
exactly when
\[
 v(q_j)\ge v(j!)\quad(j\ge0),\qquad
 v(q_j)-v(j!)\longrightarrow+\infty .
\]
Assume the geometric setting with $|Z(y)|\le p^b\norm y t$.
For $0<c<t$, put $B=b+D(t,c)$. Then only indices
$j<\max(0,B/c)$ need to be checked for integral values.
If $c>1/(p-1)$, only $j<\max(0,B/(c-1/(p-1)))$ need be
checked for the restricted integral condition.
\end{proposition}
\begin{proof}
Binomial polynomials are integral on nonnegative integers and
hence on $\Z_p$ by continuity. The inverse relation
$q_j=\sum_{i=0}^j(-1)^{j-i}\binom ji Q(i)$ proves necessity.
In the polynomial ring the transition between $X^j$ and
$(X)_j^{\rm fall}=j!\binom Xj$ is unitriangular integral,
as follows from $X(X)_j^{\rm fall}=(X)_{j+1}^{\rm fall}
+j(X)_j^{\rm fall}$. Both changes have norm at most one in
the coefficient maximum norm. Completion gives inverse isometries
on sequences tending to zero. Uniqueness by finite differences
identifies the coefficients as $q_j/j!$. This proves both directions.
Now $q_j=Z(\mathcal I z^j)$ has valuation at least $cj-B$.
Use $v(j!)\le j/(p-1)$ to obtain the cutoffs.
\end{proof}

\section{An exact integral test before solving the equation}\label{s:dp}
The preceding moment tests use the inverse operator. At an integral
ordinary point the denominator question can be settled directly on
the observation. Use $e_n=z^n/n!$ and $D=d/dz$ in this section.

\begin{theorem}[Integral ordinary charts]\label{t:dp}
Suppose $L=\sum_{i=0}^r b_i(z)D^i$, $b_i\in\cO[z]$ and
$b_r(0)\in\cO^\times$. Fix $\rho\in K^\times$. Let $Z$ be continuous
on $\A$, and set $\lambda_n=Z(e_n)$. The following are equivalent.
\begin{enumerate}
\item $Z=\Lambda L$ for an interpolant $Q\in\rho\cO\langle X\rangle$
as in Theorem~\ref{t:any}.
\item For $n\ge r$ one has $\lambda_n\in\rho\cO$ and
$\lambda_n\to0$. Moreover the series
$\sum_n\lambda_n y^{(n)}(0)$ vanishes for every formal homogeneous
solution with integral initial jets.
\end{enumerate}
There are just $r$ initial basis vectors to test for vanishing.
The factor is unique. If these conditions hold, then
\[
            \sup_{j\ge0}|q_j/j!|=\sup_{n\ge r}|\lambda_n| .
\]
In the setting of Theorem~\ref{t:geom} the vanishing condition
is precisely that $Z$ kills the horizontal space.
\end{theorem}
\begin{proof}
A formal series with bounded divided-power coordinates is written
$y=\sum y_n e_n$, $y_n=y^{(n)}(0)$. Differentiation shifts the
sequence. Multiplication is integral since
$e_j e_k=\binom{j+k}j e_{j+k}$. Thus
\[
 (Ly)_n=b_r(0)y_{n+r}+
 \sum_{\substack{i\le r,\ 0\le m\le n\\(i,m)\ne(r,0)}}
      \binom nm b_i^{(m)}(0)y_{n-m+i}.
\]
All indices other than $n+r$ are smaller. The recurrence gives
a unique bounded solution for bounded right-hand side and any
given initial jets, with norm bounded by the maximum of their
norms. For zero initial jets the solution operator $T$ is an
isometry, since $L$ is a contraction in the weak sense
$\|Ly\|_\infty\le\|y\|_\infty$. In particular the coordinate
$(T f)_n$ is an integral combination of $f_0,\ldots,f_{n-r}$
if $n\ge r$.

Assume the second condition. The sequence $\lambda$ pairs with
every bounded sequence. Define $\mu_j=\sum_{n\ge j+r}\lambda_n
(T e_j)_n$. Then $|\mu_j|\le\sup_{n\ge j+r}|\lambda_n|$. Hence
$\mu_j\to0$ and $\mu_j\in\rho\cO$. For bounded $f$, pairing
$\lambda$ with $T f$ gives $\sum_j\mu_j f_j$ in divided-power
coordinates. Indeed the tail over $n>N$ is uniformly bounded
by $\|f\|_\infty\sup_{n>N}|\lambda_n|$, and each row is finite.
Since $y-TLy$ is homogeneous, the pairings give $Z(y)=\mu(Ly)$
on polynomials. On $\A$ use moments $q_j=j!\mu_j$. They decay
exponentially by the factorial valuation, so the resulting
$\Lambda$ is continuous. Polynomial density and
Proposition~\ref{p:lattice} finish this direction.

Conversely let $\mu_j=q_j/j!$. By Proposition~\ref{p:lattice}
these coefficients are in $\rho\cO$ and tend to zero. Pair $L e_n$
with $\mu$. Only indices $j\ge n-r$ occur, with integral coefficients.
Thus $|\lambda_n|\le\sup_{j\ge n-r}|\mu_j|$ for $n\ge r$.
The equality of pairings extends to bounded divided-power sequences
by truncation. Each output coordinate stabilizes, and the tails
are uniformly small by decay of $\mu$ and $\lambda$.
Apply it first to homogeneous solutions and then to $T e_j$.
This gives the required vanishing, uniqueness and the reverse
norm inequality. In a convergent chart the formal pairing agrees
with $Z$ by Taylor convergence. This proves the theorem.
\end{proof}

\begin{corollary}[Observed jets on a smaller disc]\label{c:jets}
Assume the integral chart above. For $0\le s<r$ take any finite
integral combination of evaluations of $D^i y(t)$ for $0\le i\le s$,
$t\in p\cO$. Subtract its value on the homogeneous solution with
the same first $r$ jets at zero. For $p>2$ the resulting discrepancy
has a restricted interpolant divisible by
\[
 p^{E_p(r-s)},\qquad E_p(d)=\min_{j\ge d}\{j-v(j!)\}.
\]
This exponent is optimal. If $r-s<p$ it equals $r-s$.
\end{corollary}
\begin{proof}
The recurrence gives bounded divided-power coordinates for each
homogeneous solution. At $t$ the differentiated terms converge
since $v(t^j/j!)\ge j(p-2)/(p-1)$. Thus subtraction is a continuous
combination of initial jets and kills the formal solutions in the
pairing. On $e_n$ for $n\ge r$ the correction vanishes and each
term is $t^{n-i}/(n-i)!$, with valuation at least the integer
$(n-i)-v((n-i)!)\ge(n-i)(p-2)/(p-1)$. Put $d=r-s$. The first integer lower bound is at least $E_p(d)$.
It tends to infinity, so Theorem~\ref{t:dp} applies. The minimum
is finite to compute. Since $v(j!)<j/(p-1)$, one may stop when
$j(p-2)/(p-1)\ge d$, keeping $d$ as a candidate index.
In fact $E_p(d)\ge1+\lfloor d(p-2)/(p-1)\rfloor$, which equals
$d$ for $1\le d\le p-1$, and $E_p(d)\le d$ by taking $j=d$.
To prove sharpness take the single evaluation of $D^s y$ at $p$
with the indicated subtraction. For every $j\ge d$ its coefficient
on $e_{j+s}$ is exactly $p^j/j!$. The norm equality of
Theorem~\ref{t:dp} gives the reverse bound.
\end{proof}
For $r=3$, $s=0$, $p\ge5$, a discrepancy of this form therefore
has the factor $p^3$. A factorial block with a differential
operator of infinite order requires its own tail estimate.
The subtraction above does not identify such a block.

\begin{example}[Why a denominator bound is needed]
For the constant rank-one system with $a=1$ and $L=\theta$,
for $h\ge1$ the integral input $(1+z)z^{p^h-1}$ has normalized primitive
$z^{p^h}/p^h$. The coefficient loss is unbounded with $h$, and
adding a constant cannot repair it. The integral observation
$Z(y)=[z^{p^h}]y$ kills constants, yet
$\Lambda((1+z)z^{p^h-1})=p^{-h}$.
Thus $q_{p^h-1}+q_{p^h}=p^{-h}$. At least one moment is
nonintegral. Even a constant smooth proper family cannot give an
integral observed primitive for every integral discrepancy.
\end{example}

\begin{example}[Failure of a kernel-only test at a singularity]
Choose positive integers $k_1=1$, $n_j=\sum_{i=1}^j p^{k_i}$,
$k_{j+1}=n_j^2$ and $\alpha=\lim_j n_j\in\Z_p$.
Take $L=(x-1)\theta-\alpha x$, $x=1+z$.
Since $Lz^n=(n-\alpha)(1+z)z^n$ and $\alpha$ is not a
nonnegative integer, the analytic kernel vanishes. The observation
$Z(y)=y(p)$ is continuous. Its value on $z^{n_j}$ has valuation
$n_j$, whereas $\norm{Lz^{n_j}}c=p^{-n_j^2-cn_j}$.
No finite $B$ works in Theorem~\ref{t:any}. This is a differential
equation over $K$ with a deliberately chosen exponent. It makes
no assertion of geometric origin.
\end{example}

\section{Returning to curves with complex multiplication}\label{s:cm}
We spell out the inputs and the conversion to the arithmetic
normalization. Use the four elliptic levels of \cite{II}. The
pairs $(s,C)$ are $(1/6,1728),(1/4,256),(1/3,108),(1/2,64)$.
With $g_0=1$ set
\[
 H(T)=(T+1/2)(T+s)(T+1-s),\qquad
 L=\theta^3-CxH(\theta),\qquad
 (k+1)^3g_{k+1}=CH(k)g_k .
\]
For $n\ge1$ write $\mathbf Z_n(f)=\sum_{j<n}g_jf^j(1,j,j^2)^{\mathsf t}$.
Take $p\ge5$, $f,g$ units with $\bar g=\bar f^p$, in the regular
domain of \cite[Theorem 12.9]{II}. Centre the disc at the
Teichm\"uller lift $a$ of $\bar g$. The analytic digit column
$\mathbf D(X)$ in that proof satisfies
\[
 g_m f^{pm}\mathbf D(m)=\sum_{i=0}^{p-1}g_{pm+i}f^{pm+i}
 (1,pm+i,(pm+i)^2)^{\mathsf t}.
\]
This identity is the factorial input. The second input is the
pairing on solutions,
\[
 (\mathbf D(\theta)y)(f^p)=F^\natural(f,g)J_y(g),
 \qquad J_y=(y,\theta y,\theta^2 y)^{\mathsf t}.
\]
These series and evaluations are continuous by the Newton bounds
of \cite[Lemma 2.2 and Theorem 12.9]{II}. The change from ordinary
jets to $J_y$ is triangular with unit diagonal factors $1,x,x^2$.
Hence it is invertible on the unit residue disc.

Choose any row $\lambda_0$ and put
$\lambda_1=\lambda_0F^\natural(f,g)$. For
$Z(y)=\lambda_0(\mathbf D(\theta)y)(f^p)-\lambda_1J_y(g)$,
the second input says exactly that $Z$ kills the homogeneous
space. In this chart one may use \cite[Lemma 12.8]{II} directly
for the inverse. Summing the first input and using
Corollary~\ref{t:cut} gives
\[
 \lambda_0\mathbf Z_{pn}(f)-\lambda_1\mathbf Z_n(g)
        =-n^3g_na^nQ(n)=p^3n^3g_ng^nU(n),\qquad
 U(X)=-p^{-3}(a/g)^X Q(X).
\]
The unit power is given by the binomial expansion since
$|a/g-1|<1$. For local analyticity, restrict $X$ to a class
modulo $p^l$ with $(a/g)^{p^l}$ in the exponential disc.
Such an $l$ exists by the binomial theorem. The same local
analyticity for $Q$ follows from its exponential Mahler bound
\cite{Amice}. Integral precision of $U$ requires control after
the division by $p^3$. It is an additional assertion.

Under the regular CM hypotheses of \cite[Theorem 3.1]{II} take
$f=w$, $g=\sigma w$, $A=be$ for its CM parameter $e$, $b\ne0$,
and $\lambda_0=(A,b,0)$. Let $D$ be the fundamental discriminant
of the CM field and $R(w)=1-Cw$. The cyclic self-isogeny gives
the transported row
\[
 \lambda_1=p\,\frac{\sigma\sqrt D}{\sqrt D}
 \frac{\sigma\sqrt{R(w)}}{\sqrt{R(w)}}\,\frac b{\sigma b}
 (\sigma A,\sigma b,0).
\]
Substituting it recovers the two characters and the conjugate
short sum. When $w,A,b$ are rational and the radicands are
$p$-units the multiplier is $p(\frac{D R(w)}p)$ by Euler's
criterion. Putting $n=mp^{r-1}$ produces the height $r$ comparison.
For integral $A,b$ in the stated domain, the integral bound in that chart is the arithmetic estimate of
\cite[Theorem 3.1]{II}. The argument at a branch uses the cover
and the separate inverse of \cite[Lemma 12.8]{II}. On a regular
supersingular disc the two-step scalar return from
\cite[Theorem 6.1]{II} gives the moment input used for ramification
in \cite{I}. These special geometric identifications do not follow
from the scalar equation alone.

\section{Resonance at a regular singular centre}\label{s:res15}
Allow $a_i(0)$ in Section~\ref{s:log} to be arbitrary. Write
\[
 P(T)=T^r+\sum_{i<r}a_i(0)T^i,\quad
 M=\max\bigl(\{-1\}\cup\{n\in\Z_{\ge0}:P(n)=0\}\bigr).
\]
Keep $B,B^{-1}$ bounded. Write $J$ for truncation through degree
$M$, and $D$ for the square matrix of $JL$ on these jets, of size
zero for $M=-1$. Its entry at $n,j$, $j\le n$, is
\[
 [z^{n-j}] B(z)\Big(j^r+\sum_{i<r}a_i(z)j^i\Big).
\]
Write $\A_\rho$ for the functions analytic on $|z|<|\rho|$,
$\rho\in K^\times$, $|\rho|\le1$. Use norms in $w=z/\rho$.

\begin{theorem}[Finite obstructions and convergence]\label{t:res15}
The assertions
\[
 J:\ker L\xrightarrow{\sim}\ker D,\qquad
 L\A_\rho=J^{-1}(\operatorname{im}D)
\]
hold on each of the following discs.
\begin{enumerate}
\item If $P$ splits over $\Q$ they hold for all sufficiently
small $|\rho|$, without a horizontal isomorphism.
\item They hold at $\rho=1$ if on a cover $z=t^d$, $d>0$ an
integer, the pulled back jet system has a change of frame $G$
such that $G,G^{-1}$ are Laurent series with bounded coefficients
and finite pole orders, and
\[
 \delta_tG=dA(t^d)G-GC(t),\qquad \delta_t=t\,d/dt,
\]
where $C$ is analytic with nilpotent residue $N$ and admits the
bounded horizontal isomorphism with bounded inverse of
Theorem~\ref{t:log}. It suffices instead to have a logarithmic
frame and its inverse with the growth bounds there for $C$.
\end{enumerate}
There is a continuous linear right inverse on the image.
Its output coefficients in $w$ obey
\[
 |y_n|\le C_1(n+2)^{C_2}\max_{0\le j\le\max(n,M)}|f_j|
\]
for fixed constants $C_1,C_2$. A continuous $Z$ on that disc
factors through $L$ precisely when it vanishes on the lifts of
a basis of $\ker D$. All possible functionals $\Lambda$ then
form one translate of $\{\lambda J:\lambda D=0\}$.
\end{theorem}
\begin{proof}
On jets the diagonal is $B(0)P(n)$. Necessity follows from
$JL=DJ$. Fix a linear section on $\operatorname{im}D$ to choose
the initial coefficients of $y$. Every such choice has a unique
formal continuation by the nonzero diagonal for $n>M$.
For homogeneous solutions start from any element of $\ker D$.
The remaining point in both constructions is convergence.

\emph{Estimate after contraction.}
Use $w$ and the equation $\delta Y=AY+e_r f/B$ for
$Y=(y,\delta y,\ldots,\delta^{r-1}y)^{\mathsf t}$.
Write $R=A(0)$. For any positive $h$ make $|\rho|$ small enough
that $\|[w^j]A(\rho w)\|\le p^{-hj}$ for $j>0$. Indeed coefficients
on any fixed smaller disc have a finite weighted supremum and
a further contraction absorbs this constant for all $j\ge1$.
This preserves $\delta$ and conjugates $D$ by the diagonal of
powers of $\rho$. For each $n>M$ put $S_n=(nI-R)^{-1}$. Then
\[
 \log_p\|S_n\|\le c+\sum_{\lambda}v^+(n-\lambda),\qquad
 v^+(x)=\max(v(x),0),
\]
by the adjugate formula, where roots are counted with multiplicity
and $c\ge0$ bounds the logarithms of the norms of the minors.
If $\lambda=a/b$ in lowest terms, only $p\nmid b$ can contribute.
On any subinterval of $[0,n]$ of length $l$ (number of integers)
avoiding zeros, indices with $p^j\mid bi-a$ occupy one congruence
class. Their number is at most $l/p^j+1$ and there are none for
$p^j>|b|_{\infty}n+|a|_{\infty}$. Summing gives at most
$l/(p-1)+O_\lambda(\log(n+2))$ for the sum of $v^+(i-\lambda)$.
This bound also applies to every subset of the interval.

Expand
\[
 Y_n=S_n\left([w^n](e_r f/B)+
            \sum_{j=1}^n [w^j]A(\rho w)Y_{n-j}\right)
\]
recursively down to forcing terms or initial jets.
On a path from $n$ to $i$ the positive steps contribute at most
$p^{-h(n-i)}$. All inverse indices are distinct, lie above $M$
and belong to $[i,n]$. Their product costs at most
$p^{(c+r/(p-1))(n-i+1)}(n+2)^{O(1)}$ by the interval bound
on $[\max(i,M+1),n]$. Take $h>c+r/(p-1)$. Initial jets cost
a fixed constant and $B^{-1}$ is bounded. The ultrametric
inequality gives the estimate independently of the number of paths.
With arbitrary homogeneous jets the same argument bounds the
continuation by a polynomial times the initial norm.

\emph{The original disc under the frame hypothesis.}
Write $H$ for the logarithmic frame of $C$. The proof for
nilpotent $N$ in Theorem~\ref{t:log} uses only nilpotence for
the frame identity and its bounds. In formal Laurent series put
$W=H^{-1}G^{-1}Y(t^d)$. Differentiation gives
\[
 (\delta_t-N)W=H^{-1}G^{-1}d e_r(f/B)(t^d)=U.
\]
At every nonzero integer $j$ we have
$W_j=\sum_{i=0}^{r-1}N^i U_j/j^{i+1}$ by multiplication by
$jI-N$. This costs a constant times $(1+|j|_\infty)^r$.
There are only finitely many negative indices. The constant
coefficient $W_0$ is already fixed as a linear function of a
finite jet of $Y$ because $H^{-1}G^{-1}$ has finite pole order.
It satisfies $-NW_0=U_0$ by formal existence.

If $G^{-1}$ and $G$ have pole bounds $b_-,b_+$, the coefficient
of $t^{dn}$ in $GHW$ uses only $-b_-\le j\le dn+b_+$.
These $U_j$ use $f$ at most through
$n+\lceil(b_-+b_+)/d\rceil$. To remove later data, for a given
$n$ truncate $f$ at $\max(n,M)$. It still satisfies the jet
condition and gives the same $Y_n$ by triangularity. For $W_0$
the finite continuation through $\lfloor b_-/d\rfloor$ costs a
fixed constant with this input. Each coefficient of $H,H^{-1}$
in the indicated convolutions is bounded by a fixed polynomial
in $n+2$. Taking maximum norms gives the desired bound, also
for homogeneous solutions with prescribed jets.

\emph{Passage to functionals.}
For $0<c'<c$ the supremum of $(n+2)^{C_2}p^{-(c-c')n}$ is
finite and the terms tend to zero. This proves convergence and
continuity from the input norm at $c'$ to the output norm at $c$.
Extend the inverse to an operator $T$ by first projecting $Jf$
onto $\operatorname{im}D$ and leaving all later coefficients
unchanged. Then $y-TLy$ is homogeneous, so $ZT$ works exactly
when $Z$ kills the kernel. A difference of two choices kills
all inputs with zero jet and its row on jets annihilates $D$.
Conversely every such row kills the image.
\end{proof}

\begin{corollary}[All permissible normalizations]\label{c:res15}
Write $|\rho|=p^{-h_0}$ and suppose
$|Z(y)|\le p^b\norm{y(\rho w)}{t}$, $t>0$, and that $Z$ kills
the lifted kernel. For each $0<c<t$ there is a constant $B_c$
such that all the possible Mahler sequences on $u=1+z$ have
the form
\[
 q_j=ZT(z^j)+\lambda J(z^j),\qquad
 v(ZT(z^j))\ge (h_0+c)j-B_c,\qquad \lambda D=0.
\]
If $h_0+c>1/(p-1)$, existence of an integral restricted
interpolant is equivalent to the finite conditions
\[
 v(q_j)\ge v(j!)\quad
 (0\le j\le\max(M,\lceil B_c/(h_0+c-1/(p-1))\rceil))
\]
for one such row $\lambda$.
\end{corollary}
\begin{proof}
The proof above gives the bound for $ZT$ by taking $c'=c$
and output norm at $t$. More explicitly take $p^{B_c}$ to be
$p^b$ times the norm bound for the initial projection in the
$c$-norm times
$C_1p^{c\max(M,0)}\sup_{n\ge0}(n+2)^{C_2}p^{-(t-c)n}$.
Now $z^j=\rho^jw^j$. Binomial expansion gives the asserted
moments, and $\lambda J$ does not affect indices above $M$.
Since $v(j!)\le j/(p-1)$, the excess tends to infinity, so
Proposition~\ref{p:lattice} gives the equivalence. The finite
row constraints are linear lattice conditions after choosing a
basis of the left kernel. No change is needed in the polynomial
identity for the cutoff since it is exact before evaluation.
\end{proof}

\begin{example}[Resonance and radius]\label{e:res15}
For $L=\delta(\delta-1)+z$ there are two diagonal zeros, but
$(f_0,f_1)=(0,y_0)$ leaves only $y_1$ free. With $f=0$ the
solution starting at $y_1=1$ has
$y_n=(-1)^{n-1}/(n!(n-1)!)$ for $n\ge1$ by the recurrence.
Its radius is $p^{-2/(p-1)}$ by the factorial valuation.
Thus a statement on the entire unit disc based solely on
rational exponents and the finite jet would be false. In contrast,
$L=\delta-a/d$ with integers $a,d$, $d>0$, admits $G=t^a$ and
$C=0$ on $z=t^d$ even for $p\mid d$. The sole possible obstruction
is the coefficient at $a/d$ when it is a nonnegative integer.
\end{example}

\subsection{The exact small-divisor condition for a fixed indicial polynomial}
One can remove the rationality restriction. For an indicial root
$\lambda$ in a finite splitting field define
\[
 b_\lambda(n)=\max\bigl(\{0\}\cup
 \{v(i-\lambda):0\le i\le n,\ i\in\Z,\ i\ne\lambda\}\bigr).
\]
Only approximation by nonnegative integers is relevant.
Small divisors in regular singular equations are classical
\cite[Chapter 7]{Ked}. We give the precise quantifier for the
inhomogeneous jet problem used here.

\begin{theorem}[Uniformity over operators with given indicial data]\label{t:small15}
For fixed monic $P\in K[T]$ the following are equivalent.
\begin{enumerate}
\item $b_\lambda(n)=o(n)$ for every root $\lambda$.
\item For every analytic Euler operator above with indicial
polynomial $P$ there is a radius such that on every smaller
concentric open disc the two jet isomorphisms of
Theorem~\ref{t:res15} hold, with continuous right inverse on
the image.
\end{enumerate}
The polynomial bound for coefficients holds for all such operators
after contraction precisely when all $b_\lambda(n)=O(\log(n+2))$.
This includes every indicial polynomial with algebraic-number
roots. The radius may depend on the operator.
\end{theorem}
\begin{proof}
On any interval $[a,b]\subset[0,n]$ of integer indices avoiding
a root, choose $i$ where $v(i-\lambda)$ is largest. For every
other $j$ the ultrametric inequality gives
$v(j-i)\ge v(j-\lambda)$. Thus
\[
 \sum_{j=a}^b v^+(j-\lambda)
 \le b_\lambda(n)+v\big((i-a)!(b-i)!\big)
 \le b_\lambda(n)+(b-a)/(p-1).
\]
In the path estimate this replaces the rational congruence
count. The resulting loss is at most a constant times
$p^{\sum_\lambda b_\lambda(n)}$ in norm. Subexponential growth
is absorbed by the strict difference of the two norm parameters,
so the same proof gives continuity and the jet assertions.
Logarithmic growth gives the polynomial bound. For an algebraic
number choose its primitive irreducible polynomial $Q$ over
$\Z$. At each nonroot $i$ the nonzero integer $Q(i)$ has
archimedean size at most $C(n+1)^{\deg Q}$. Its valuation is
at most the base-$p$ logarithm of this bound. Factoring $Q$
bounds $v(i-\lambda)$ by this valuation plus a constant since
the valuations of all other factors are bounded below by
$\min(0,v(\lambda'))$ for the other roots $\lambda'$. This
proves the assertion for algebraic numbers.

Conversely take $L=P(\delta)$, unchanged by rescaling. If
the first condition fails, some root admits infinitely many
$i>M$ with $v(i-\lambda)\ge\epsilon i$ for fixed $\epsilon>0$.
Indeed a maximizing index for an unbounded sequence of such
maxima cannot remain bounded. The other factors of $P(i)$ have
valuations bounded below uniformly. In the scaled variable $w$
the input $\sum_{i>M}w^i$ has zero prescribed jet, yet every
formal inverse has coefficient $1/P(i)$ for $i>M$. Along the
chosen subsequence these coefficients grow at least as
$p^{\epsilon i-O(1)}$, contradicting analyticity on the open
unit disc in $w$. The same input shows that a polynomial
bound forces $v(i-\lambda)=O(\log(i+2))$ from above at
nonroots above $M$. Taking maxima gives the second necessity.
\end{proof}
The finite normalization test of Corollary~\ref{c:res15}
continues to hold in the subexponential case, using the new loss
in the norm supremum. This is a statement about small discs
and a specified observation on them. It gives no automatic
extension of an observation defined only on functions on a
larger disc.

\section{A meromorphic Frobenius at the singular point}\label{s:pole16}
The formal reduction below is the classical shearing of a regular
singularity followed by removal of the nonresonant terms. For the
general background on exponents and estimates with Frobenius see
Kedlaya \cite[Chapters 7 and 18]{Ked}. We give the coefficient
argument because the disc in the inhomogeneous problem must stay
fixed. All Laurent series in this section have only finitely many
negative powers. A bounded one has bounded coefficients in both
the negative and positive ranges.

\begin{theorem}[Full disc from a meromorphic comparison]\label{t:pole16}
Use the system and jet $D$ of Theorem~\ref{t:res15}. Let
$\varphi(z)=z^q u(z)$ with $q=p^a>1$, $u(0)=1$ and
$|u-1|_0<1$. Suppose $F$ and $F^{-1}$ are bounded Laurent matrices
and
\[
 \delta F=A F-\frac{\delta\varphi}{\varphi}F A(\varphi).
\]
Then every indicial root is rational with denominator prime to $p$.
Over a finite extension of constants there is an invertible Laurent
matrix $G$ and a constant matrix $R$ such that
\[
 \delta G=AG-GR,\qquad
 \max\{|[z^n]G|,|[z^n]G^{-1}|\}\le C(n+2)^b\quad(n\ge0).
\]
The spectrum of $R$ consists of the representatives in $[0,1)$
of the indicial roots modulo integers. On the original open unit
disc all conclusions of Theorem~\ref{t:res15} and
Corollary~\ref{c:res15} hold.
\end{theorem}

\begin{proof}
\emph{Formal reduction.}
Work over a finite splitting field for $A(0)$. Group the eigenvalues
in classes modulo $\Z$. In each class select the lowest eigenvalue,
using integer differences to order that class. We first move all
others down to it. In a constant basis of generalized eigenspaces
put the spaces still needing to be lowered first. Gauge by
$S=\operatorname{diag}(zI,I)$. The transformed matrix is
\[
 S^{-1}AS-S^{-1}\delta S=
 \begin{pmatrix} A_{11}-I&z^{-1}A_{12}\\
                        zA_{21}&A_{22}\end{pmatrix}.
\]
Since $A_{12}(0)=0$, there is no pole. The new residue is block
upper triangular, with the selected eigenvalues lowered by one,
including their multiplicities. Repeat in a fresh constant basis.
The sum of the integer distances to the chosen representatives
decreases strictly until it is zero. This procedure allows merging
of generalized eigenspaces. Write the resulting matrix as
$R+\sum_{i>0}A_i z^i$. A further change $H=I+\sum_{n>0}H_nz^n$
to constant residue is determined by
\[
 (nI-\operatorname{ad}R)H_n=\sum_{i=1}^n A_iH_{n-i}.
\]
In a triangular basis the eigenvalues of the commutator are differences
of eigenvalues of $R$. None is a positive integer. Hence the recursion
is solvable, and composition gives a formal Laurent gauge $G$ with
formal Laurent inverse. No convergence has been used.

\emph{Comparison of exponents.}
Write $E=\exp(R\log u)$ formally. It is well defined since $u-1$
has zero constant term. Put $B=G^{-1}FG(\varphi)E$. Differentiating,
using $\delta E=R(\delta u/u)E$ and $\delta\varphi/\varphi=q+\delta u/u$,
gives $\delta B=RB-qBR$. On the block from the generalized
$\mu$-space to the generalized $\lambda$-space, the equation for
$B_n$ is
\[
 (n-\lambda+q\mu)B_n=N_\lambda B_n-qB_nN_\mu ,
\]
where $N_\nu$ is the nilpotent part on the corresponding block.
The operator on the right is nilpotent by the binomial theorem.
Thus this block can occur only for $n=\lambda-q\mu$. The same
argument for the inverse uses $\delta B^{-1}=qRB^{-1}-B^{-1}R$.
Both matrices are Laurent polynomials. Invertibility makes
multiplication by $q$ a surjection of the finite set of residue
classes onto itself, hence a permutation. For each class there
is a $d>0$ with $(q^d-1)\lambda\in\Z$. This gives rationality
and the asserted denominators, including for the original eigenvalues.
Right multiplication of $G$ by an integral power of $z$ on each
generalized eigenspace shifts that block of $R$ by the negative of
the power. Normalize the representatives and form $E,B$ again.

\emph{Coefficient growth without a radius loss.}
On a normalized block,
\[
 E=u^\lambda\sum_{i=0}^{r-1}
             N_\lambda^i(\log u)^i/i! .
\]
The binomials of $\lambda$ and $-\lambda$ are integral by continuity
from nonnegative integers in $\Z_p$. The logarithm is bounded because
$|u-1|_0^j|1/j|\to0$. The displayed formula and its inverse show
that $E^{\pm1}$ are bounded. For any integer $m$, including negative
ones, $u^m$ has integral coefficients. Now
\[
 G=F G(\varphi)E B^{-1},\qquad
 G^{-1}=B E^{-1}G^{-1}(\varphi) F^{-1}.
\]
Choose $a_0\ge0$ so that both series on the left start in degree
at least $-a_0$. Let $M(n)$ be the maximum of one and the norms
of their coefficients through $n$. In either product the outside
factors have a fixed total pole bound $b_0\ge0$ and their norm
product is at most a constant $C_0\ge1$. The term of original
degree $m$ after substitution starts at $qm$ and is multiplied
by $u^m$. Consequently
\[
 M(n)\le C_0 M(\lfloor(n+b_0)/q\rfloor)\quad(n\ge0).
\]
For $n>b_0/(q-1)+1$, subtract $b_0/(q-1)$ from the argument
at each step. The excess contracts by at least a factor $q$.
After $O(1)+\log_q(n+2)$ steps only finitely many initial
coefficients enter. This proves the polynomial bound.

\emph{Inhomogeneous equation and descent.}
For the formal continuation $Y$ of a compatible jet put
$W=G^{-1}Y$, $U=G^{-1}e_r f/B(z)$, where $B(z)$ here denotes the
scalar leading factor of $L$. At each integer $j$ the equation is
$(jI-R)W_j=U_j$. Except at $j=0$ on the zero block, the inverse
on the $\lambda$-block is
$\sum_{i=0}^{r-1}N_\lambda^i/(j-\lambda)^{i+1}$.
For $\lambda=b/d$, $p\nmid d$, the norm of $1/(j-\lambda)$ is
at most $|dj-b|_\infty$ since the numerator of $j-\lambda$
is a nonzero integer. This is $O(1+|j|_\infty)$. On the exceptional
block $W_0$ is already fixed by finitely many initial coefficients of
$Y$. The finite-pole convolution in Theorem~\ref{t:res15} applies
with $d=1$ for the covering degree. In detail, truncate the input
at $\max(n,M)$, which preserves $Y_n$. If both gauges have pole
bound $a_0$, only $-a_0\le j\le n+a_0$ occur in $[z^n]GW$.
The two polynomial gauge bounds and the inverse estimate give the
claimed polynomial loss. The fixed finite jet for $W_0$ costs a
constant by the original recurrence. The normalized continuation
and the homogeneous lifts were defined over $K$ before extension,
so the same bounds hold over $K$. The continuity and the description
of all functionals now follow from the final part of
Theorem~\ref{t:res15}. This proves Theorem~\ref{t:mer16} as well.
\end{proof}

The horizontal identity is assumed for a linear comparison. If a
finite-order automorphism of coefficients occurs, one may iterate
through its order when the composite lift has the displayed form.
For instance this holds for the pure power lift. A comparison on
an outer annulus alone need not supply the finite pole bounds used
here. The theorem gives a primitive on the full disc for the stated
charts. Its integral normalization still depends on the observation.

\begin{corollary}[Analytic comparisons, with variable Frobenius power]
\label{c:analytic16}
Allow a finite extension of the constants. The following conditions
on the regular singular system are equivalent.
\begin{enumerate}
\item For some $q=p^a>1$ and $u$ as above there is a comparison
as in Theorem~\ref{t:pole16}, with both Laurent matrices analytic
on $0<|z|<1$ and of finite pole order at zero. The coefficients
need not be bounded.
\item There is a Laurent gauge to constant residue with the same
analyticity and pole conditions in both directions, and the
indicial roots are rational with denominators prime to $p$.
\end{enumerate}
In the second condition one can take the comparison in the first
for $u=1$ and every sufficiently divisible exponent $a$. Either
condition gives the two jet isomorphisms and continuous right inverse
on the original disc, and the same finite integral test when
$c>1/(p-1)$ is available in Corollary~\ref{c:res15}.
\end{corollary}
\begin{proof}
The formal argument proving Theorem~\ref{t:pole16} is unchanged.
For each $\epsilon>0$ the coefficients of degree $i$ of each outer
factor are bounded by $C_\epsilon p^{\epsilon i}$, with the finitely
many negative indices included by increasing the constant. Since
$m\ge-a_0$, their combined degree in a contribution to the
coefficient at $n$ is at most $n+qa_0$. Thus the previous recursion
has an extra factor $C'_\epsilon p^{\epsilon n}$ at each step.
The sum of the successive arguments is at most
$qn/(q-1)+O(\log(n+2))$. Hence
$\limsup n^{-1}\log_p M(n)\le\epsilon q/(q-1)$. Letting
$\epsilon$ decrease to zero gives analyticity of both gauges.
The two convolutions in the inhomogeneous calculation cost
$p^{o(n)}$ in place of a polynomial, which is absorbed by any
strict difference of the norm parameters as in Theorem~\ref{t:small15}.

Conversely the exponents of a constant residue in an arbitrary
Laurent frame agree modulo integers with the original ones.
Indeed compare it to the formal frame constructed above. The
transition satisfies the same block equation with $q=1$,
so invertibility identifies the classes. Shift the blocks into
$[0,1)$ and use Jordan form. Choose $q$ so that $(q-1)\lambda$
is integral for all blocks, possible since the denominators are
prime to $p$. In a block of size $l$ with ones on the superdiagonal
take
\[
 B_\lambda=z^{(1-q)\lambda}
                \operatorname{diag}(1,q,\ldots,q^{l-1}).
\]
For its diagonal factor $D_0$, one has $ND_0=qD_0N$, so
$\delta B=RB-qBR$ on summing the blocks. Then
$F=G B G(z^q)^{-1}$ and its inverse have the required analyticity
and finite poles. Differentiating gives the required identity.
This converse makes no boundedness assertion.
\end{proof}

\section{Universal integrality for a fixed presentation}\label{s:dual17}
Let $D=d/dz$, $\kappa=\cO/\pi$. Allow a square system of size $b$,
\[
 L=\sum_{i=0}^r B_i(z)D^i,\quad B_i=\sum_{j\ge0} B_{ij}z^j
 \in M_b(\cO[[z]]),\quad \mathcal D=c_0(\mathbb N_0,\cO^b).
\]
Here $c_0$ means sequences tending to zero. At radius $p^{-c}$
differentiation costs at most $p^c$ and the matrices are bounded
by one. For $y\in\A^b$ its jets $y_n=D^ny(0)$ decay exponentially
by the factorial valuation formula, using $0<c<1/(p-1)$.
Thus $Z_\lambda(y)=\sum_n\lambda_n^{\mathsf t}y_n$ is continuous
for $\lambda\in\mathcal D$. Testing on $e_n=z^n/n!$ times the
coordinate vectors distinguishes them. By Proposition~\ref{p:lattice}
these observations correspond precisely to tuples of restricted
integral interpolants of the same coefficient sup norm.

Encode sequences by $\sum_n\lambda_n X^n$. Transposition of $D$
gives multiplication by $X$ and transposition of $z$ gives
$\partial=d/dX$, since $ze_n=(n+1)e_{n+1}$. Therefore
\[
 Z_{T\mu}=Z_\mu L,\qquad
 T=\sum_i X^i\sum_{j\ge0} B_{ij}^{\mathsf t}\partial^j
       \quad\text{on }\cO\langle X\rangle^b .
\]
On polynomials in $X$ the inner sums terminate and the norm is at
most one. Completion gives the formula since the error in pairing
is bounded by the error in $\mu$ times the supremum of the jets of $Ly$.
Reduction gives $\kappa[X]^b$. As $\partial^p=0$ there, only $j<p$
matters. The map commutes with $W=X^p$. Take its matrix $M_L(W)$
over $\kappa[W]$ in $1,X,\ldots,X^{p-1}$ for each coordinate.
This uses the central-variable representation underlying the
$p$-determinant, cf.~\cite[p.~7]{KE17}, here on the reduced
observation lattice.

\begin{proof}[Proof of Theorem~\ref{t:univ17}]
Put $H=\ker(L:\A^b\to\A^b)$, $d=\dim_K H<\infty$ and
$\Delta_L=\det M_L$. Restriction of $\mathcal D$ to $H$ has image
a full lattice of rank $d$ in $H^\vee$. Indeed the coordinate
observations separate $H$, and their evaluations on a fixed basis
are uniformly bounded. Thus the image spans and lies in a scaled
copy of $\cO^d$, so is finite free. Write $H^\perp$ for the kernel.
Then $T\mathcal D\subseteq H^\perp$.

If equality holds, reduction gives a cokernel for $M_L$ of
dimension $d$ over $\kappa$. A singular $M_L$ would give a
cokernel of positive rank over $\kappa[W]$, of infinite dimension
over $\kappa$. Otherwise Smith reduction gives dimension
$\sum\deg d_i=\deg_W\Delta_L$ for invariant factors $d_i$.

Conversely let $\Delta_L\ne0$, $a=\deg_W\Delta_L$. The map $T$
is an isometry since after division by the largest common power
of $\pi$, injectivity modulo $\pi$ preserves nonzero reduction.
Choose polynomial lifts $v_1,\ldots,v_a$ of a $\kappa$-basis of
the reduced cokernel. Then
\[
 \mathcal D=T\mathcal D\ \oplus\ \bigoplus_{i=1}^a\cO v_i .
\]
Indeed decompose a given reduction as an image plus a combination
of the basis. Subtract the image of a lifted preimage and the
lifted combination. Divide the remainder by $\pi$ and repeat.
The successive preimages and coefficients weighted by powers of
$\pi$ give convergent sums. In a relation all scalar coefficients
vanish modulo $\pi$ by independence, and the preimage vanishes
modulo $\pi$ by injectivity. Iteration proves directness.

The free quotient of rank $a$ surjects onto the lattice on $H$
of rank $d$. Consequently $H^\perp/T\mathcal D$ is free of
rank $a-d$. For $a=d$ this proves existence, and the isometry
gives uniqueness and the norm assertion. If $\Delta_L=0$, the
obstruction module has infinite-dimensional reduction, by
splitting off the finite free quotient on $H$.
\end{proof}

\begin{corollary}[Ordinary and Euler presentations]\label{c:geom17}
For an integral square system as above with $d=br$ the universal
property holds exactly when $B_r(0)$ is invertible over $\cO$.
For a scalar equation in integral Euler form
$L=\sum_i a_i(z)(zD)^i$ with finite-dimensional analytic kernel,
it holds exactly when the indicial polynomial
$P(T)=\sum_i a_i(0)T^i$ has no root in the prime field after reduction.
\end{corollary}
\begin{proof}
Index a column of the reduced matrix by $X^j$, $0\le j<p$, and
the coordinate. The largest possible exponent is $j+r$, contributed
by $B_r(0)^{\mathsf t}$ alone. For a determinant term, subtract
the sum of the row exponents $0,\ldots,p-1$, repeated $b$
times, from the sum of the selected exponents and divide by $p$
to obtain its degree in $W$. Thus the degree is at most $br$.
Equality requires the leading contribution in every column.
Multiplication by $X^r$ permutes the residues modulo $p$ with
the appropriate powers of $W$, so the coefficient at $W^{br}$
is $\pm\det(\overline{B_r(0)})^p$. This proves the first assertion.

In Euler form the transpose of $zD$ is $X\partial$.
Each nonconstant Taylor monomial in a coefficient strictly lowers
the degree in the transposed operation, or gives zero. The matrix
is triangular with diagonal $\bar P(j)$ for $0\le j<p$. If the
product is nonzero, every $P(n)$ for $n\ge0$ is a unit. Comparison
at the first nonzero coefficient gives $H=0$. The theorem now
proves both directions.
\end{proof}

For a scalar presentation in Corollary~\ref{c:gm} with integral
ordinary differential coefficients, $d=r$. Thus the leading
coefficient at the centre decides the question for the entire
divided-power observation lattice. For example let an integral
connection have an integral cyclic row whose derivatives of
orders $0,\ldots,r-1$ under the dual connection form an integral
basis. Its next derivative is an integral linear combination of
them, giving a monic equation. Both frame changes are bounded
since the determinant has unit constant coefficient. Likewise
$DI-A(z)$ with integral $A$ passes on any chart with a full analytic
horizontal basis. Multiplying the equation by $\pi$ destroys this
property.

In contrast, a positive-order Euler presentation with monic
indicial polynomial and rational exponents of denominators prime
to $p$ always has a residue root. For $L=zD$ the observation
$Z(y)=y_p$ kills constants but the $p$th coordinate of every
$T\mu$ belongs to $p\cO$. A meromorphic Frobenius alone does
not remove this obstruction. A particular arithmetic row can
still pass the individual test.

\section{Integral observations across the poles of a logarithmic frame}
\label{s:gauge18}
The determinant criterion addresses an entire lattice at once. A
singular chart may fail that test even when the observation of
interest has an integral factor. We now give an exact row test on
such charts. In particular it allows nilpotent residues and a
frame and inverse with poles of different orders.

Take $\delta=z\,d/dz$, $A\in M_b(\A)$ and $L=\delta I-A(z)$.
Work over a finite extension of constants if necessary. Suppose
$G,G^{-1}$ are Laurent matrices analytic on the punctured disc with
finite poles at zero, satisfying
\[
 \delta G=AG-GR,\qquad R\in M_b(K),\qquad
         \operatorname{Spec}(R)\subset\Q\cap[0,1).
\]
The frame in Theorem~\ref{t:pole16} has these properties.
Fix integers $d\ge1$, $e\ge0$ with
\[
 P=z^d G,\qquad Q=z^eG^{-1}\quad\text{analytic at zero},
 \qquad k=d+e,\qquad QP=PQ=z^k I .
\]
The strictly positive shift $d$ avoids every indicial zero.
As in Section~\ref{s:dual17}, a sequence $\lambda$ tending to
zero represents the observation $Z_\lambda$ on divided powers.
Write $\mathcal C=c_0(\mathbb N_0,K^b)$ and
$\mathcal D=c_0(\mathbb N_0,\cO^b)$. For an analytic matrix
$B=\sum_{j\ge0} B_jz^j$, define
\[
 (B^*\lambda)_n=\sum_{j\ge0}\frac{(n+j)!}{n!}
                  B_j^{\mathsf t}\lambda_{n+j},\qquad
 C_B=\sup_{j\ge0}|j!|\,\|B_j\| .
\]
Here and below use maximum entry norms. Analyticity on the open
unit disc gives $\|B_j\|\le C p^{cj}$ for any fixed
$0<c<1/(p-1)$ with a suitable $C$. Thus $C_B$ is finite and
the series converges. The integer $\binom{n+j}{j}$ has norm at
most one, so
\[
 \|(B^*\lambda)_n\|\le C_B\sup_{l\ge n}\|\lambda_l\| .
\]
This is the transpose on $\mathcal C$. Indeed testing on
$z^n/n!$ gives the formula, and polynomial truncations converge
in every smaller disc. The transpose of $\delta$ multiplies
coordinate $n$ by $n$. In particular these operators preserve
support in the initial segment $0\le n<k$.

\begin{theorem}[Tail and finite obstruction]\label{t:row18}
For $\lambda\in\mathcal C$ compute, in the indicated order,
\[
 \eta_n=((n+d)I-R^{\mathsf t})^{-1}(P^*\lambda)_n,
 \qquad
 u_{n+k}=\frac{n!}{(n+k)!}(Q^*\eta)_n,\qquad
 u_0=\cdots=u_{k-1}=0.
\]
Require first $\eta\in\mathcal C$, then $u\in\mathcal D$.
Let $L_k$ denote the matrix of $L$ on the first $k$ divided-power
coordinates, i.e.\ on $\A^b/z^k\A^b$. Then $Z_\lambda=Z_\mu L$
for some $\mu\in\mathcal D$ if and only if both requirements
hold and
\[
    (\lambda-L^*u)_{<k}\in L_k^{\mathsf t}\cO^{bk}.
\]
All choices of $\mu$ have exactly the displayed tail. Their
initial $k$ entries are precisely the solutions of the indicated
linear system.
\end{theorem}
\begin{proof}
Put $T=(\delta+d)I-R$, $S=z^k I$. Differentiating the two
frame identities gives
\[
 LP=PT,\qquad TQ=Q(L+kI),\qquad LS=S(L+kI).
\]
The transposes are well defined on $\mathcal C$. If
$\lambda=L^*\mu$, then $P^*\lambda=T^*P^*\mu$.
Every diagonal block of $T^*$ is invertible by the spectrum
condition, proving $\eta=P^*\mu$. It follows that
$Q^*\eta=S^*\mu$. In coordinate $n$ this is
$(n+k)!\mu_{n+k}/n!$. Thus the specified tail and both
requirements are necessary.

Conversely, by construction $T^*\eta=P^*\lambda$ and
$S^*u=Q^*\eta$. The frame identities imply
\[
 S^*\lambda=Q^*T^*\eta=(L+kI)^*Q^*\eta
                 =(L+kI)^*S^*u=S^*L^*u .
\]
The kernel of $S^*$ consists exactly of sequences supported
below $k$. The remaining discrepancy can therefore be removed
precisely by adding to $u$ a sequence supported there and solving
the stated finite system. This proves sufficiency and uniqueness
of the tail. To descend an integral factor from a finite extension
of constants, choose a linear retraction of its integer ring onto
the original integer ring which fixes one. It exists because the
quotient by the original ring is torsion-free and finite over a
discrete valuation ring. Apply it coordinatewise to the factor
and extend scalars back to the fraction field. It commutes with
the original operator and convergent sums.
\end{proof}

\begin{corollary}[A terminating test with effective data]\label{c:row18}
Suppose $Z_\lambda$ kills the analytic horizontal space and
$\|\lambda_n\|\le A_0 p^{-cn}$, $c>0$. With effective coefficient
access to the matrices and observation, effective bounds on their
growth as above, and the finite matrix $L_k$ given exactly with
Smith reduction, integrality is a finite-precision test. No
decision about the exact vanishing of an infinite numerical
series is required.
\end{corollary}
\begin{proof}
Choose a positive common denominator $D$ of the eigenvalues of
$R$. For $n\ge0$ the integer $D(n+d-\alpha)$ lies between one and
$D(n+d)$ for each eigenvalue $\alpha$. The determinant and adjugate
therefore give
\[
 \|\eta_n\|\le A_1 (n+d)^b p^{-cn},\qquad
 A_1=A_0C_P\max(1,\|R\|)^{b-1}D^b .
\]
In particular $\eta\in\mathcal C$. The same polynomial bound
applies to $T^{-1}$ in ordinary Taylor coordinates, so it maps
$\A^b$ into $\A^b$. Using $|1/(n+i)|\le n+i$ for $1\le i\le k$,
we obtain
\[
 \|u_{n+k}\|\le C_Q A_1(n+k)^{k+b}p^{-cn}
                 \sup_{j\ge0}(1+j)^bp^{-cj} .
\]
The supremum and a tail cutoff are effective by comparing
successive terms. Hence $u\in\mathcal C$ and its integrality
requires only finitely many residue tests.

It remains to handle possible zero pivots in $L_k$. Over $K$ the
discrepancy $r=\lambda-L^*u$ is supported below $k$ and annihilates
$\ker L$. If $Ly=f\in z^{2k}\A^b$, then
\[
 v=P T^{-1}(z^{-k}Qf)\in z^k\A^b,\qquad Lv=f .
\]
Indeed $T^{-1}$ preserves the order filtration and $PQ=z^kI$.
Thus $Z_r(y)=Z_r(y-v)=0$. The functional $Z_r$ factors over the
field through the first $2k$ coordinates of $Ly$. Extend it from
that finite-dimensional image by linear algebra. This produces a
solution over $K$ supported below $2k$ for the residual equation.
Adding it to $u$ gives a factor of $\lambda$ over $K$. The tail
uniqueness proved above over $\mathcal C$ forces the added
sequence to be zero in coordinates $k,\ldots,2k-1$. In particular
the finite system over $K$ is consistent. Its zero Smith rows are
therefore automatic. After clearing denominators, divisibility
by its nonzero invariant factors uses finite precision only.
The exponential bounds and the estimate for $B^*$ control every
tail in evaluating the required residues.
\end{proof}

For example take $L=\delta I-N$ with $N^b=0$ constant, $G=I$,
$d=1$, $e=0$. The tail is
$\mu_n=\sum_{i=0}^{b-1}(N^{\mathsf t})^i\lambda_n/n^{i+1}$
for $n\ge1$, and $-N^{\mathsf t}\mu_0=\lambda_0$.
For $b=1$, $N=0$, exponential decay and $\lambda_0=0$ leave just
the divisibilities $\lambda_n\in n\cO$. This illustrates why an
integral test for one observation can terminate even when the
universal property fails.
\begin{corollary}[Scalar Euler equations]\label{c:eulerrow18}
Let $D_0=B(\delta^b+\sum_{i=0}^{b-1}a_i\delta^i)$ with
$a_i,B,B^{-1}\in\cO[[z]]$. In the companion matrix $A$, put
ones just above the diagonal, $(-a_0,\ldots,-a_{b-1})$ in the
last row and zeros elsewhere. If the frame hypotheses hold for
this $A$, the row test for $\lambda=(\ell,0,\ldots,0)$ decides
exactly whether $Z_\ell=Z_\nu D_0$ with $\nu$ integral and
tending to zero. Under the effective hypotheses of
Corollary~\ref{c:row18} this scalar test terminates.
\end{corollary}
\begin{proof}
Evaluating $Z_\lambda=Z_\mu L$ on the column
$(y,\delta y,\ldots,\delta^{b-1}y)^{\mathsf t}$ gives
$\nu=(B^{-1})^*\mu^{(b)}$, where $\mu^{(j)}$ denotes component
$j$. Conversely, given $\nu$ put $\mu^{(b)}=B^*\nu$ and, for
$j=b,\ldots,2$, set
\[
 \mu^{(j-1)}=\delta^*\mu^{(j)}+a_{j-1}^*\mu^{(b)} .
\]
Every operation preserves the integral lattice by the displayed
estimate for multiplication and the formula for $\delta^*$.
Components $2,\ldots,b$ of $L^*\mu$ now vanish by construction.
Evaluation on the same column identifies its first component
with $\ell$. Finally the indicated columns for $D_0 y=0$ exhaust
the horizontal space, so the annihilation hypotheses agree.
\end{proof}

\section{Limitations and open problems}
The results distinguish an exact norm test for any polynomial
equation, automatic analytic primitives on good ordinary charts,
and stronger integral estimates for particular rows. At arbitrary
singularities the test is an infinite family of finite conditions.
It need not be a terminating decision algorithm. Neither a
preferred arithmetic observation nor a canonical integral cyclic
basis is asserted for every degeneration.

\subsection*{Code and reproducibility}
\noindent The shared software and data deposit has reserved DOI
\href{https://doi.org/10.5281/zenodo.25796106}{\texttt{10.5281/zenodo.25796106}}.
The directory \texttt{PF/} contains the programs for this article.
Its \texttt{README.md} lists the inputs, dependencies and commands.
The root manifest records the SHA-256 digest of each file.

The supplementary script \texttt{test\_operator.py} compares the
cutoff formula with direct polynomial action and checks finite
moment conditions and the denominator example. The additional test \texttt{resonance15.py} compares the rank
of a jet with that of longer truncations in rational arithmetic.
It checks the resonant example coefficient by coefficient.
The script \texttt{gauge.py} reconstructs observations in a
rank-two example with a pole in each frame and a nondiagonal
residue. All three scripts in \texttt{PF} use Python 3.11 or later,
with assertions enabled and only the standard library. No general
identity depends on these tests.

\subsection*{Provenance statement}
The opening question for trinomial products is due to
V.~Men\dj{}u\v{s}i\'c. ChatGPT and Codex assisted the
mathematical development, writing and computational checks.
Independent review is pending.


\begin{thebibliography}{99}
\bibitem{CompV} V.~Men\dj{}u\v{s}i\'c and S.~Pineda Montoya,
Exact boundary terms and higher differences of weighted trinomial
sums, companion paper.
\bibitem{SunI} Z.-H.~Sun, Interpolation and Ramanujan-type
supercongruences, \href{https://hexagonmath.org/2612.10502v1}{2612.10502v1}.
\bibitem{SunL} Z.-H.~Sun, Ramanujan-type supercongruences involving
$\binom{2k}k\binom{3k}k\binom{6k}{3k}$,
\href{https://hexagonmath.org/2612.10570v1}{2612.10570v1}.
\bibitem{SunQ} Z.-H.~Sun, Ramanujan-type supercongruences involving
$\binom{2k}k^2\binom{4k}{2k}$,
\href{https://hexagonmath.org/2612.10579v1}{2612.10579v1}.
\bibitem{LS} Y.-T.~Li and Z.-H.~Sun, Supercongruences and local
splitting of hypergeometric truncations,
\href{https://hexagonmath.org/2612.11271v1}{2612.11271v1}.
\bibitem{Joint} S.~Pineda Montoya and V.~Men\dj{}u\v{s}i\'c,
Supercongruences for Ap\'ery-like sequences and truncated periods,
\href{https://hexagonmath.org/2612.08173v1}{2612.08173v1}.
\bibitem{II} V.~Men\dj{}u\v{s}i\'c and S.~Pineda Montoya,
Prime dilations on supersingular discs and weighted supercongruences
at CM parameters, companion paper.
\bibitem{Lazda} C.~Lazda, Incarnations of Berthelot's conjecture,
\href{https://arxiv.org/abs/1508.06787}{arXiv:1508.06787}.
\bibitem{KE17} A. Kanel-Belov and A. Elishev, On planar algebraic curves and holonomic $D$-modules in positive characteristic, \href{https://arxiv.org/abs/1412.6836}{arXiv:1412.6836}, p.~7.
\bibitem{Ked} K.~S.~Kedlaya, $p$-adic differential equations,
\href{https://www.cambridge.org/core/books/abs/padic-differential-equations/regular-singularities/A74858DF6156AE35A0CB89F966C12B17}{Cambridge University Press, Chapter 7},
and \href{https://kskedlaya.org/18.787/frob-struct.pdf}{Frobenius structures, MIT 18.787}.
\bibitem{Mirror} C.~Krattenthaler and T.~Rivoal, On the integrality of the Taylor coefficients of mirror maps,
\href{https://arxiv.org/abs/0907.2577}{arXiv:0907.2577}.
\bibitem{Amice} Y.~Amice, Interpolation $p$-adique,
\emph{Bull. Soc. Math. France} \textbf{92} (1964), 117--180.
\bibitem{I} V.~Men\dj{}u\v{s}i\'c and S.~Pineda Montoya,
Signed local factors, Newton polygons and ramification of
hypergeometric truncations, companion paper.
\end{thebibliography}
\end{document}